\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The sharp edge density of outer 5-planar graphs},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\stateindex}{ind}
\title{The sharp edge density of outer 5-planar graphs}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(M_5(n)\) be the maximum number of edges in a simple straight-line
graph on \(n\) points in strictly convex position in which each edge is
crossed by at most five other edges. We prove that
\(M_5(n)\le \lfloor(37n-64)/10\rfloor\) for every \(n\ge 3\).
The dodecagon construction of B\"ungener, Franz, Kaufmann and Pfister
attains this bound for \(n=10t+2\), \(t\ge 1\), and hence
\(M_5(n)/n\) tends to \(37/10\).
The computer-assisted proof decomposes the cyclic order along chords
crossed by at most five edges. At each cut, unfinished edges with the
same interior endpoint have the same number of crossings with completed
edges. Recording these numbers and the endpoint multiplicities gives
\(16\,807\) states. An integer potential on the states bounds the number
of edges completed at each join. We give a reproducible finite calculation
of the potential and a separate verification of its inequalities.
\end{abstract}

\section{Introduction}

A convex drawing of a simple graph places its vertices in strictly
convex position and draws its edges as straight segments. Two edges
cross if their relative interiors intersect. The \emph{local crossing
number} of the drawing is the maximum, over its edges, of the number of
other edges crossing that edge. We take this number to be zero for
an edgeless drawing. We count crossing partners even when several
edges pass through the same point. We call a graph \emph{outer
\(k\)-planar} if it admits a convex drawing of local crossing number
at most \(k\).
Write \(M_k(n)\) for the largest size of such a graph on \(n\) vertices.

The problem of determining \(M_k(n)\) also arises in the study of book
drawings. The edges on a single page can be drawn so that crossings
correspond exactly to alternating endpoints in the spine order.
In their work on book crossing numbers, \'Abrego et al.~\cite{abrego}
determined the extremal numbers for
\(0\le k\le 4\). One may count just the diagonals in that problem,
since all \(n\) sides of the convex hull can be added without creating
a crossing. For \(k=5\), B\"ungener, Franz, Kaufmann and
Pfister~\cite[Theorems~1 and~2]{bfkp} proved the upper bound \(4n-9\)
and constructed drawings with \(37t+1\) edges on \(10t+2\) vertices
by joining dodecagons along sides. We prove the matching upper bound.

\begin{theorem}\label{thm:main}
For every integer \(n\ge 3\),
\[
 M_5(n)\le \left\lfloor\frac{37n-64}{10}\right\rfloor .
\]
For every integer \(t\ge 1\), \(M_5(10t+2)=37t+1\). Moreover,
\(\displaystyle\lim_{n\to\infty}M_5(n)/n=37/10\).
\end{theorem}

To see the choice of constants in the proof, include all hull sides,
distinguish one of them and set aside the other \(n-1\). The desired
bound allows at most \(27(n-2)/10\) further edges, including the
distinguished side.
A triangulation rooted at that side gives \(n-2\) joins. If \(q\) edges
become complete at a join, we therefore assign it weight \(10q-27\).
Individual weights can be positive. We will bound their sum by zero
using information about the edges that still cross the current cut.

The triangulation method of Firman, Gutowski, Kryven, Okada and
Wolff~\cite[Lemmas~6 and~7]{firman} provides cuts of bounded piercing
number for maximal outer \(k\)-planar graphs. Section~\ref{sec:cut}
gives a direct interval argument for the property we need, valid for
the given drawing without a maximality hypothesis.
Section~\ref{sec:join} describes the data that suffice to count
crossings at a join. We prove the upper bound from a local inequality
in Section~\ref{sec:sum} and establish that inequality by an integer
calculation in Section~\ref{sec:calculation}. Section~\ref{sec:sharp}
gives the construction and illustrates a tight inequality in the
calculation.

\section{Intervals of bounded piercing number}\label{sec:cut}

Fix a drawing of \(G\) as in Theorem~\ref{thm:main} and label the
vertices \(0,\ldots,n-1\) in cyclic order. Write \(xy\) for an edge
with \(x<y\). Two edges cross precisely when their endpoints are
distinct and alternate in the cyclic order. Indeed, edges incident
to a common vertex meet only there, and among four distinct vertices
only the diagonals of their convex quadrilateral cross. Thus we can
realize any given order on a circle without changing the crossing
relation.

For \(a<b\), let \(I=[a,b]\) be the interval of vertices from \(a\)
through \(b\), with interior \(I^\circ=(a,b)\). An edge is
\emph{complete} for \(I\) if both endpoints belong to \(I\), and
\emph{unfinished} for \(I\) if one endpoint lies in \(I^\circ\) and
the other outside \(I\). The number \(p(a,b)\) of unfinished edges
is the \emph{piercing number} of \(ab\). It counts the edges crossing
the segment \(ab\) whether or not \(ab\) is in \(G\). In particular,
edges joining a boundary vertex \(a\) or \(b\) to the exterior of \(I\)
are excluded from this count.

\begin{lemma}\label{lem:split}
If \(p(a,b)\le 5\) and \(b-a\ge 2\), there exists \(w\in(a,b)\)
with \(p(a,w)\le 5\) and \(p(w,b)\le 5\).
\end{lemma}

\begin{proof}
Form the multiset \(S\) of interior endpoints of unfinished edges,
one copy for each edge. Write \(s=|S|\), and denote counts with
multiplicity by \(S_{<v}\), \(S_{>v}\) and \(S_{(x,y)}\) for the
indicated ranges. If \(s>0\), let \(z\) be the entry of rank
\(\lceil s/2\rceil\) in the sorted multiset. If \(s=0\), take
any \(z\in(a,b)\).

For \(a\le v\le b\), let \(H(v)\) count the complete edges \(ij\)
other than \(ab\) with \(i<v<j\). In particular \(H(a)=H(b)=0\).
For \(a<v<b\) we have
\begin{equation}\label{eq:cuts}
 p(a,v)\le H(v)+S_{<v},\qquad p(v,b)\le H(v)+S_{>v}.
\end{equation}
An edge piercing \(av\) goes from \((a,v)\) either to the exterior
of \(I\) or to \((v,b]\). An edge piercing \(vb\) goes from \((v,b)\)
either to the exterior or to \([a,v)\). The edge \(ab\) pierces
neither cut. If \(H(z)=0\), the choice \(w=z\) works.

Otherwise choose \(xy\) counted by \(H(z)\) with \([x,y]\) maximal
under inclusion among those intervals. In particular \(x<z<y\).
Every edge \(ij\) counted by \(H(x)\) satisfies \(i<x<j<y\),
since \(j\ge y\) would contradict maximality. Likewise every edge
counted by \(H(y)\) satisfies \(x<i<y<j\). These two sets are
disjoint, and every edge in them crosses \(xy\). Each unfinished
edge whose interior endpoint lies in \((x,y)\) also crosses \(xy\).
It follows that
\begin{equation}\label{eq:span}
 H(x)+H(y)+S_{(x,y)}\le 5.
\end{equation}

The median choice gives \(S_{<x}\le S_{>x}\) and
\(S_{>y}\le S_{<y}\), also when \(S\) is empty. By~\eqref{eq:cuts},
if \(x\) is interior, both cuts there have piercing number at most
\(B_x=H(x)+S_{>x}\). The corresponding bound at an interior \(y\)
is \(B_y=H(y)+S_{<y}\). Since the two multiset counts cover \(S\)
with intersection precisely the copies in \((x,y)\),
\[
 B_x+B_y=H(x)+H(y)+s+S_{(x,y)}\le 5+s\le 10 .
\]
If both vertices are interior we may use the one with the smaller
bound. If \(x=a\), then \(y<b\) because \(xy\ne ab\), and
\(B_y=H(y)+S_{(x,y)}\le 5\) by~\eqref{eq:span}. If \(y=b\),
the same inequality gives \(B_x=H(x)+S_{(x,y)}\le 5\) with \(x>a\).
\end{proof}

The root interval \([0,n-1]\) has piercing number zero.
Recursively split each interval of length \(b-a\ge 2\) at a
vertex given by Lemma~\ref{lem:split}. The children \([a,w]\)
and \([w,b]\) have smaller lengths, so the resulting full binary
tree has the \(n-1\) intervals \([i,i+1]\) as its leaves and
\(n-2\) internal nodes. Every interval in this tree has piercing
number at most five.

\section{States and joins}\label{sec:join}

\subsection{Data at a cut}

For a tree interval \(I=[a,b]\), write \(r_I(v)\) for the number of
unfinished edges with interior endpoint \(v\). Call each \(v\) with
\(r_I(v)>0\) a \emph{group}. The list of the positive multiplicities
in increasing order of \(v\) is the \emph{shape} \(T_I\). The
\emph{load} at a group is
\[
 d_I(v)=\#\{xy\in E(G):a\le x<v<y\le b\}.
\]
Every unfinished edge at \(v\) crosses exactly these complete edges,
regardless of the location of its exterior endpoint. Hence the load
is common to all copies at \(v\) and belongs to \(\{0,\ldots,5\}\).
The \emph{state} \(\sigma_I=(T_I,d_I)\) records the shape and the load
vector in the same order. Crossings between two unfinished edges do
not enter either load. When one of the edges becomes complete, the
strict order test will account for its crossing with the other.

A formal shape is any list of positive integers of sum at most five,
including the empty list. For a shape \(T\) of length \(\ell(T)=j\),
its partial sums form a \(j\)-element subset of \(\{1,\ldots,5\}\).
Successive differences, starting at zero, recover the list. Thus there
are \(2^5=32\) shapes and, on allowing all six loads at each group,
\[
 \sum_{j=0}^5\binom{5}{j}6^j=7^5=16\,807
\]
formal states. We denote the unique state of empty shape by \(\varnothing\).

\subsection{The local constraints}

At a split \(a<w<b\) let \(L,R\) be the child shapes. Retain the
ordered positions
\[
 a,\quad X_1,\ldots,X_{\ell(L)},\quad w,\quad
 Y_1,\ldots,Y_{\ell(R)},\quad b ,
\]
where the \(X_i\) and \(Y_j\) are the left and right groups,
respectively. Let \(\mu_v\) be the multiplicity at a child group \(v\).
Write \(d_X,d_Y\) for the child load vectors, combine them as \(d_v\)
on the groups, and set \(d_a=d_w=d_b=0\).

A \emph{pattern} for \(L,R\) consists of the following choices.
\begin{enumerate}
\item Choose a subset \(F\) of the pairs of types
\[
 X_iY_j,\qquad X_i b,\qquad aY_j,\qquad ab .
\]
Require \(\deg_F(v)\le\mu_v\) at each child group \(v\), and put
\(r_v=\mu_v-\deg_F(v)\) there.
\item Set \(r_a=r_b=0\) and choose an integer \(r_w\ge 0\) so that
\(\sum_v r_v\le 5\). The positive \(r_v\), in order, constitute the
parent shape \(T\).
\end{enumerate}
For \(ij\in F\), \(i<j\), and for retained interior positions \(v\),
put
\begin{align}
 c_{ij}&=\#\{f\in F:\text{the endpoints of } f
                \text{ and }ij\text{ alternate}\}
                +\sum_{i<v<j}r_v,\label{eq:c}\\
 h_v&=\#\{ij\in F:i<v<j\}.\label{eq:h}
\end{align}
The child loads are \emph{admissible} if
\begin{align}
 d_i+d_j+c_{ij}&\le 5 &&(ij\in F),\label{eq:edge}\\
 d_v+h_v&\le 5 &&(r_v>0).\label{eq:load}
\end{align}
The resulting parent load vector is
\begin{equation}\label{eq:parent}
 D=(d_v+h_v)_{v:\,r_v>0}
\end{equation}
in increasing order of \(v\). We call the pattern together with
admissible loads a \emph{join}.

\begin{lemma}\label{lem:join}
Each split of the interval tree gives a join. Its newly complete
edges are exactly \(F\), and its parent state is \((T,D)\).
\end{lemma}

\begin{proof}
The children have no complete edge in common, since they share only
\(w\). An edge complete in the parent and in neither child has one
endpoint strictly to the left of \(w\) and one strictly to its right.
Unless its left endpoint is \(a\), the edge was unfinished for the
left child, so this endpoint is a left group. The corresponding
statement on the right holds unless the endpoint is \(b\).
This gives the four types in \(F\), with no repeated pair by simplicity.
Each new edge uses one copy at each child group it meets. At a child
group every unused copy goes outside \([a,b]\). The unfinished edges
at \(w\) in the parent went unrecorded in both children because \(w\)
was a boundary vertex. Taking their number as \(r_w\) gives the
parent multiplicities, of sum \(p(a,b)\le 5\).

Consider a new edge \(ij\). The complete edges in the left child
crossing it are precisely those strictly spanning \(i\), of which
there are \(d_i\), including the case \(d_a=0\). The right child
contributes \(d_j\) by the same argument. Among newly complete edges
the crossing partners are exactly the alternating pairs with \(ij\).
Any other partner must join a vertex strictly between \(i\) and \(j\)
to the exterior of \([a,b]\). There are \(\sum_{i<v<j}r_v\) such
edges. These disjoint classes give the entire left side
of~\eqref{eq:edge}, proving that inequality.

At a surviving left group no complete edge of the right child spans
the group, and conversely for a surviving right group. At \(w\)
neither child has a complete edge strictly spanning \(w\). Thus the
only increase in each load comes from the \(h_v\) new edges spanning
that position. Since \(r_v>0\), some unfinished edge bears this load,
which proves~\eqref{eq:load} and~\eqref{eq:parent}.
\end{proof}

For example, take \(L=(2)\), \(R=(1)\), \(F=\{X_1Y_1,ab\}\) and
\(r_w=1\). One copy survives at \(X_1\) and none at \(Y_1\).
The edge \(X_1Y_1\) spans just the copy at \(w\), whereas \(ab\)
spans both remaining copies. Hence \(c_{X_1Y_1}=1\) and \(c_{ab}=2\).
The parent has shape \((1,1)\) with loads \((d_{X_1}+1,2)\).
In particular, the load of the group that disappears still matters
through \(d_{X_1}+d_{Y_1}\le 4\).

Lemma~\ref{lem:join} gives the inclusion needed for an upper bound.
The calculation can impose inequalities even for formal joins for
which no drawing exists.

\section{From a local potential to the edge bound}\label{sec:sum}

We use the following finite statement, proved in
Section~\ref{sec:calculation}. For a join \(J\), let
\(g(J)=10|F|-27\).

\begin{lemma}[Potential certificate]\label{lem:potential}
There is an integer function \(P\) on the formal states with
\(P(\varnothing)=0\), nondecreasing in the loads at each fixed shape,
such that every join \(J\) satisfies
\begin{equation}\label{eq:potential}
 P(T,D)\ \ge\ P(L,d_X)+P(R,d_Y)+g(J).
\end{equation}
\end{lemma}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:main}]
For an interval \(I=[a,b]\) let \(e_I\) count its complete edges,
and let \(f_I\) count those of the form \(i(i+1)\), \(a\le i<b\).
We prove by induction up the tree that
\begin{equation}\label{eq:induction}
 A_I:=10(e_I-f_I)-27(b-a-1)\le P(\sigma_I).
\end{equation}
At a leaf \(e_I=f_I\) and the state is empty, giving equality. At
an internal node with children \(I_1=[a,w]\) and \(I_2=[w,b]\),
consecutive edges partition between the children, and
Lemma~\ref{lem:join} gives \(e_I=e_{I_1}+e_{I_2}+|F|\). Since
\(b-a-1=(w-a-1)+(b-w-1)+1\), we have
\[
 A_I=A_{I_1}+A_{I_2}+g(J)
     \le P(\sigma_{I_1})+P(\sigma_{I_2})+g(J)
     \le P(\sigma_I),
\]
where the last step uses Lemma~\ref{lem:potential}.

The root has empty state and at most \(n-1\) consecutive edges.
The remaining hull side \(\{0,n-1\}\), if present, belongs to \(F\)
at the root. Thus~\eqref{eq:induction} gives
\[
 10|E(G)|\le 10(n-1)+27(n-2)=37n-64 .
\]
Taking the integer part proves the bound.
\end{proof}

\section{The integer certificate}\label{sec:calculation}

\subsection{A finite recurrence}

Order states of a given shape by coordinatewise comparison of their
load vectors. For a table \(Q\) with entries in
\(\mathbb Z\cup\{-\infty\}\), define
\[
 (\mathcal{C} Q)(T,D)=\max_{U\le D}Q(T,U).
\]
This is the least nondecreasing majorant at each shape. Write
\(\mathcal{J}(T,D)\) for the set of all joins with parent state \((T,D)\)
and \(\sigma_L(J),\sigma_R(J)\) for the child states of \(J\).
Define
\begin{align}
 W_t(J)&=P_t(\sigma_L(J))+P_t(\sigma_R(J))+g(J),\label{eq:weight}\\
 Q_t(T,D)&=\max\left\{P_t(T,D),\,
           \max_{J\in\mathcal{J}(T,D)} W_t(J)\right\},\label{eq:relax}\\
 P_{t+1}&=\mathcal{C} Q_t .\label{eq:close}
\end{align}
Here the maximum over the empty set is \(-\infty\), which is
absorbing for addition. Start with \(P_0(\varnothing)=0\) and \(-\infty\)
elsewhere. Each pass retains the preceding entries and incorporates
all inequalities using the preceding table on the right. Thus
\(P_{t+1}\ge P_t\), and every \(P_t\) is nondecreasing in the loads.
In fact, every potential \(P\) satisfying Lemma~\ref{lem:potential}
dominates every \(P_t\). This holds at \(t=0\). If \(P_t\le P\),
then~\eqref{eq:potential} gives \(Q_t\le P\), and monotonicity of
\(P\) gives \(\mathcal{C}Q_t\le P\). Thus a finite table with empty
entry zero that is unchanged by one pass is the least such potential.
We exhibit this equality of successive tables after a prescribed
number of passes.

\begin{table}[tbp]
\centering
\caption{Successive tables. The sum includes only finite entries.
The last column counts strict updates during~\eqref{eq:relax} in
the order of Appendix~\ref{app:generator}, before~\eqref{eq:close}.}
\label{tab:passes}
\smallskip
\begin{tabular}{r r r r r}
\hline
\(t\) & Finite entries of \(P_t\) & Sum & \(P_t(\varnothing)\) & Updates\\
\hline
0 & 1       & \(0\)           & 0 & ---\\
1 & 31      & \(-560\)        & 0 & 10\\
2 & \(2\,551\) & \(-114\,794\) & 0 & \(1\,886\)\\
3 & \(16\,807\) & \(-1\,101\,842\) & 0 & \(42\,459\)\\
4 & \(16\,807\) & \(-1\,015\,030\) & 0 & \(11\,330\)\\
5 & \(16\,807\) & \(-958\,223\) & 0 & \(10\,860\)\\
6 & \(16\,807\) & \(-948\,575\) & 0 & \(3\,188\)\\
7 & \(16\,807\) & \(-943\,696\) & 0 & \(1\,634\)\\
8 & \(16\,807\) & \(-943\,580\) & 0 & 57\\
9 & \(16\,807\) & \(-943\,580\) & 0 & 0\\
\hline
\end{tabular}
\end{table}

\subsection{Enumerating the patterns}

The complete program is in Appendix~\ref{app:generator}. A shape
with \(j\) groups has a length-\(6^j\) array. The zero-based address
of \(U=(u_1,\ldots,u_j)\) is
\begin{equation}\label{eq:index}
 \stateindex(U)=\sum_{i=1}^{j} u_i6^{i-1}.
\end{equation}
For instance the final array for shape \((1)\) is
\((-27,-17,-12,-5,-5,-5)\).
For a pass we copy \(P_t\) to a working table \(Q\), keeping \(P_t\)
fixed. A shape absent from the source table has only \(-\infty\)
entries, so no join using it as a child can improve \(Q\).

For each ordered pair of available child shapes, the procedure
\texttt{choose} visits the left groups in order. At \(X_i\) it builds
a strictly increasing list of neighbors from the right groups and
\(b\). It may end the list at any point, or append any later neighbor
provided each group used has a copy left. The recursion consumes one
copy at each group used and restores the counts on return. After
these lists, \texttt{finish} chooses whether to add \(aY_j\) for each
right group with a remaining copy. If the total residual multiplicity
at child groups is \(s\), it tries each \(r_w=0,\ldots,5-s\) and
both choices for \(ab\). There are no choices when \(s>5\).
Every pattern specifies a unique sequence of neighbor lists and
remaining choices. Conversely these decisions enforce precisely the
multiplicity and simplicity restrictions.

For each pattern, \texttt{evaluate} computes~\eqref{eq:c}
and~\eqref{eq:h}. A pattern is discarded if some \(c_{ij}>5\)
or some \(h_v>5\) with \(r_v>0\). Since all loads are nonnegative,
a pattern admits some assignment if and only if it admits the
all-zero assignment. These tests are exactly the latter condition.
Over all \(32^2\) ordered shape pairs there are \(5\,793\,060\)
patterns, of which \(2\,142\,173\) survive.

\subsection{Maximizing over loads}\label{sec:caps}

For a surviving pattern put \(b_{ij}=5-c_{ij}\) for each \(ij\in F\).
Initially give each child group an upper bound \(u_v=5\), and set
\(u_a=u_w=u_b=0\). Reduce \(u_v\) to at most \(5-h_v\) whenever
\(r_v>0\). Reduce both \(u_i\) and \(u_j\) to at most \(b_{ij}\) for
each \(ij\in F\). These bounds enforce every one-variable condition.
The remaining conditions have the form
\begin{equation}\label{eq:links}
 d_i+d_j\le b_{ij},\qquad i\text{ a left group},\quad
 j\text{ a right group}.
\end{equation}

The procedure \texttt{solve} fixes loads in the order of the groups.
At a left group \(i\), for each \(d_i\) from \(0\) to \(u_i\), replace
each linked right bound by
\(\min\{u_j,b_{ij}-d_i\}\) for that branch. The difference is
nonnegative by the initial reduction. At a right group all incident
constraints have already been incorporated, so every value from zero
through its current bound is possible. This recursion covers all
admissible vectors. A zero bound fixes the variable at zero and
requires no change to any neighbor. If \(r_v=0\) and there is no
constraint to a later group, we may use the current upper bound at
\(v\). This choice maximizes the child entry by monotonicity and
affects neither the parent vector nor any future choice.

For pruning, let \(U_X,U_Y\) use the fixed values at assigned groups
and the current upper bounds elsewhere. Let \(D_0\) be given
by~\eqref{eq:parent} using the fixed values and zero at all unassigned
groups. Every completion has \(D\ge D_0\), and by monotonicity
\begin{equation}\label{eq:prune}
 W_t(J)\le B:=P_t(L,U_X)+P_t(R,U_Y)+10|F|-27 .
\end{equation}
This holds even if the two upper vectors together violate
some constraint~\eqref{eq:links}. If \(B\le Q(T,D_0)\), the whole
branch may be omitted. Indeed, the final operation \(\mathcal{C}\) will
propagate at least \(Q(T,D_0)\) to all its possible outputs. If the
branch reaches a point with no variables left to test, the bounds
are jointly attainable and \(D_0\) is the exact output. In this case
we update \(Q(T,D_0)\) by the maximum with \(B\).

Finally, for each coordinate \(i\) of each shape, scan array addresses
in increasing order. When digit \(i\) is positive, take the maximum
of the current entry and the entry \(6^{i-1}\) places earlier.
This takes prefix maxima in that coordinate. After all coordinates
it gives \(\mathcal{C} Q\). The pruning argument shows that this table equals
\(\mathcal{C} Q_t\), even though some individual updates in~\eqref{eq:relax}
may have been omitted.

\subsection{Bounds on the computation}

There are at most \(5+5+3=13\) positions. Each edge in \(F\) other
than \(ab\) uses at least one of the ten available child copies,
so \(|F|\le 11\), and each left group has at most five linked right
groups. These bounds give the array sizes in the listing.
The program represents \(-\infty\) by \(-1000\) and skips sums
involving that value. Since \(-27\le g(J)\le 83\), induction
in~\eqref{eq:weight}--\eqref{eq:close} bounds finite entries after
\(t\) passes between \(-27(2^t-1)\) and \(83(2^t-1)\).
Through pass three the lower bound is at least \(-189\). At that
point every entry is finite, and thereafter none decreases. Thus
the sentinel is distinct from every finite maximum throughout the
calculation. Even \(16\,807\cdot 83(2^9-1)<2^{31}-1\), so 32-bit
signed integers suffice for the entries and sums. The search counters
use \texttt{long long}.

\begin{proof}[Proof of Lemma~\ref{lem:potential}]
The enumeration and maximization above implement one pass
of~\eqref{eq:weight}--\eqref{eq:close} after the coordinatewise
maxima. Table~\ref{tab:passes} gives the results. Both \(P_8\) and
\(P_9\) are everywhere finite. Since \(P_9\ge P_8\) and their sums
agree, \(P_9=P_8\) entrywise. Thus \(P=P_8\) satisfies
\eqref{eq:potential} by~\eqref{eq:relax} and~\eqref{eq:close}.
Its empty entry is zero, and it is nondecreasing by construction.
\end{proof}

\subsection{Direct verification of the certificate}\label{sec:direct}

One can also check \(P\) directly, without running any recurrence.
The supplementary archive \texttt{APPENDIX.zip} contains the plain
table \texttt{verify/potential.txt}. Each line starts with the
multiplicities concatenated as digits, or a dash for the empty shape,
followed by the entries in the order~\eqref{eq:index}. From the
extracted directory run
\begin{verbatim}
python verify/check_main.py
\end{verbatim}
The alternative command \texttt{python standalone.py} runs the same
checks with an embedded copy of the table. Both use only the Python~3
standard library. The checker enumerates all compositions of sums
zero through five, checks the shape set and array lengths, verifies
\(P(\varnothing)=0\), and compares entries differing by one in a single
coordinate to establish monotonicity.

The checker enumerates patterns differently from the generator.
First, writing \(V^*\) for list reversal, it checks
\(P(T,D)=P(T^*,D^*)\) on every state. Reversing the vertex order
exchanges \((L,R)\) with \((R^*,L^*)\) and preserves both alternation
and strict containment. Thus it preserves all constraints and the
potential inequality. It suffices to visit the pairs \(L\le R^*\)
in lexicographic order, giving weight two to strict inequality and
weight one to equality. In the equality case the checker visits
all patterns for that pair.

For each such pair it generates the \(X_iY_j\) edges as zero-one
matrices, choosing the ones in each row from columns with remaining
capacity. The row and column sums are bounded by \(L\) and \(R\).
Among groups with unused copies it then chooses any subset to join
to the opposite corner, each at most once, leaving at most five
copies in total. Denote the resulting edge set by \(F_0\) and the
residual sum by \(s\). Before the crossing tests there are exactly
\(2(6-s)\) extensions, from \(0\le r_w\le 5-s\) and the two choices
for \(ab\).

All edges of \(F_0\) strictly span \(w\). Consequently two such edges
alternate exactly when their left and right endpoints increase in
the same strict order. Starting with \(r_w=0\), increasing \(r_w\)
by \(u\) adds \(u\) to each \(c_{ij}\) for \(ij\in F_0\).
If \(|F_0|>5\), a positive \(u\) already violates~\eqref{eq:load}
at \(w\). Adding \(ab\) leaves the other \(c_{ij}\) unchanged,
increases each interior \(h_v\) by one, and imposes just
\(s+u\le 5\) for the new edge itself. The checker tests the increments
at every surviving position for both choices of \(ab\).

For each pattern feasible at zero loads, the checker uses the bounds
of Section~\ref{sec:caps} with the supplied \(P\) on both sides.
A branch passes if the upper bound in~\eqref{eq:prune} is at most
\(P(T,D_0)\). If the comparison fails and there is no variable left
to branch on, an admissible assignment violates~\eqref{eq:potential}
and the checker stops with an error. The final output, counting both
orientations, is
\begin{verbatim}
32 shapes, 16807 entries
5793060 patterns, 2142173 feasible at zero loads
All potential inequalities verified.
\end{verbatim}

\section{Sharpness and the limiting density}\label{sec:sharp}

We use the construction of B\"ungener et al.~\cite[Theorem~2]{bfkp}.
For completeness, Table~\ref{tab:block} specifies a block on a convex
dodecagon with vertices \(0,\ldots,11\). Include all twelve hull
sides. For a diagonal \(ij\), count the other diagonals with one
endpoint in \((i,j)\) and the other outside \([i,j]\).
This gives the last column, also computed by the checker in
Section~\ref{sec:direct}.

\begin{table}[htbp]
\centering
\caption{The 26 diagonals of a block. Counts correspond in order to
the larger endpoints in the same row.}
\label{tab:block}
\smallskip
\begin{tabular}{r l l}
\hline
Smaller endpoint & Larger endpoints & Crossing partners\\
\hline
0 & \(7,8,9,10\) & \(5,4,4,3\)\\
1 & \(3,6,7,8,9,10,11\) & \(5,5,1,2,4,5,4\)\\
2 & \(4,5,6,7,8\) & \(4,5,4,2,5\)\\
3 & \(5,6,7\) & \(3,4,4\)\\
4 & \(6,7\) & \(3,5\)\\
5 & \(7\) & \(4\)\\
7 & \(9\) & \(5\)\\
8 & \(10,11\) & \(4,5\)\\
9 & \(11\) & \(3\)\\
\hline
\end{tabular}
\end{table}

\begin{proof}[Proof of sharpness and the limit in Theorem~\ref{thm:main}]
The block has \(12+26=38\) edges, each crossed by at most five others.
To attach a copy along a hull side \(uv\), insert the ten new vertices
between \(u\) and \(v\) in cyclic order, using \(uv\) as a side of the
copy. Realize the new order on a circle. Alternation within each piece
is unchanged, and the two pieces lie in opposite closed half-planes
of the common chord. They share only \(u,v\) and the edge \(uv\),
so no crossing is introduced. There is a hull side available for
each further attachment.

Each additional copy contributes ten vertices and 37 edges. Thus
\(t\ge 1\) copies have \(10t+2\) vertices and \(37t+1\) edges, and
\[
 10(37t+1)=37(10t+2)-64 .
\]
For \(n\ge 12\), take \(t=\lfloor(n-2)/10\rfloor\) and add the
remaining at most nine vertices as isolated points on the circle.
Then
\[
 \frac{37t+1}{n}\le \frac{M_5(n)}{n}\le\frac{37n-64}{10n}.
\]
Both outside terms tend to \(37/10\).
\end{proof}

\subsection{A tight join}

In the block of Table~\ref{tab:block}, split \([0,11]\) at \(9\).
The left groups \(1,8\) each have two unfinished edges and load
three. The right group \(10\) has three unfinished edges and load
one. The six new edges, written as endpoint pairs, are
\[
 (0,10),\ (0,11),\ (1,10),\ (1,11),\ (8,10),\ (8,11).
\]
For instance, \((1,10)\) crosses three complete edges of the left
child, one of the right child and the new edge \((8,11)\).
The entries of \(P\) at the two child states are
\[
 P\bigl((2,2),(3,3)\bigr)=-16,\qquad
 P\bigl((3),(1)\bigr)=-17 .
\]
The parent state is empty, and~\eqref{eq:potential} is tight since
\(-16-17+10\cdot 6-27=0\). More generally, whenever a drawing
attains \(10|E(G)|=37n-64\), all the local inequalities in any
such decomposition are tight. Indeed, their nonnegative slacks
sum to the difference between the root potential and the root
quantity in~\eqref{eq:induction}. Equality in the edge bound forces
all \(n-1\) consecutive edges to be present, so this difference is zero.

\section{Discussion}

Gluing explains why the limiting density also determines the
constant term in this upper bound. If a drawing with \(n\) vertices
and \(m\) edges violated \(10m\le 37n-64\), we could add all missing
sides and still have \(10(m-1)>37(n-2)\), with \(m\) now denoting
the enlarged size. Joining \(t\) copies along sides gives
\(t(n-2)+2\) vertices and \(t(m-1)+1\) edges. Their ratio of edges
to vertices tends to \((m-1)/(n-2)>37/10\).

To examine other orders, define the deficit
\[
 \delta(n)=\left\lfloor\frac{37n-64}{10}\right\rfloor-M_5(n).
\]
An extremal drawing contains every hull side, so attaching one
dodecagon gives \(M_5(n+10)\ge M_5(n)+37\). Consequently
\(0\le\delta(n+10)\le\delta(n)\). Along each residue class modulo
ten the integer deficit eventually stabilizes. In particular,
\(M_5(n+10)=M_5(n)+37\) for all sufficiently large \(n\).
The theorem gives deficit zero for \(n\equiv 2\pmod{10}\), \(n\ge12\).
It would be interesting to determine the remaining eventual deficits
and the first value of \(n\) at which each stabilizes.

\bibliographystyle{plain}
\bibliography{refs}

@article{abrego,
  author = {{\'A}brego, Bernardo and Kinzel, Julia and
            Fern{\'a}ndez-Merchant, Silvia and Lagoda, Evgeniya and
            Sapozhnikov, Yakov},
  title = {On book crossing numbers of the complete graph},
  journal = {SIAM J. Discrete Math.},
  volume = {38},
  number = {2},
  year = {2024},
  pages = {1686--1700},
  doi = {10.1137/20M138260X},
  note = {\href{https://doi.org/10.1137/20M138260X}{doi:10.1137/20M138260X}.
          Extended version, \href{https://arxiv.org/abs/1607.00131v3}{arXiv:1607.00131v3}}
}

@inproceedings{bfkp,
  author = {B{\"u}ngener, Aaron and Franz, Jakob and Kaufmann, Michael and
            Pfister, Maximilian},
  title = {A first view on the density of {$5$-planar} graphs},
  editor = {L{\"o}ffler, Maarten and Miksch, Silvia},
  booktitle = {34th International Symposium on Graph Drawing and Network
               Visualization (GD 2026)},
  series = {Leibniz International Proceedings in Informatics},
  volume = {396},
  pages = {33:1--33:17},
  publisher = {Schloss Dagstuhl -- Leibniz-Zentrum f{\"u}r Informatik},
  year = {2026},
  doi = {10.4230/LIPIcs.GD.2026.33},
  note = {\href{https://doi.org/10.4230/LIPIcs.GD.2026.33}{doi:10.4230/LIPIcs.GD.2026.33}}
}

@inproceedings{firman,
  author = {Firman, Oksana and Gutowski, Grzegorz and Kryven, Myroslav and
            Okada, Yuto and Wolff, Alexander},
  title = {Bounding the treewidth of outer {$k$-planar} graphs via triangulations},
  editor = {Felsner, Stefan and Klein, Karsten},
  booktitle = {32nd International Symposium on Graph Drawing and Network
               Visualization (GD 2024)},
  series = {Leibniz International Proceedings in Informatics},
  volume = {320},
  pages = {14:1--14:17},
  publisher = {Schloss Dagstuhl -- Leibniz-Zentrum f{\"u}r Informatik},
  year = {2024},
  doi = {10.4230/LIPIcs.GD.2024.14},
  note = {\href{https://doi.org/10.4230/LIPIcs.GD.2024.14}{doi:10.4230/LIPIcs.GD.2024.14}}
}

\appendix
\section{Reproducing the potential from scratch}\label{app:generator}

The following C++17 program implements
\eqref{eq:weight}--\eqref{eq:close} without input files. Save the
listing as \texttt{caps.cpp}. With a compiler providing at least
32-bit \texttt{int}, one may run
\begin{verbatim}
g++ -std=c++17 -O3 caps.cpp -o caps
./caps > potential.txt
\end{verbatim}
The program writes the pass statistics to standard error and the
table to standard output. The fields \texttt{ways} and \texttt{valid}
count patterns before and after the zero-load tests,
\texttt{tried} counts calls to \texttt{solve}, and \texttt{improved}
counts strict updates. In the local numbering of \texttt{Join}, the
positions \(a,w,b\) have indices \(0,m+1,n\), respectively.
The values \texttt{factor[i]} are the place values
in~\eqref{eq:index} for surviving groups and zero elsewhere.
The arguments \texttt{a}, \texttt{b}, \texttt{idx} of \texttt{solve}
are the addresses of the vectors \(U_X,U_Y,D_0\) defined in
Section~\ref{sec:caps}.

\begingroup
\footnotesize
\begin{verbatim}
#include <algorithm>
#include <iostream>
#include <map>
#include <vector>
#include <utility>
using namespace std;

using Shape=vector<int>;
using Table=map<Shape,vector<int>>;
Table src,dst;
constexpr int pw[]={1,6,36,216,1296,7776};
long long ways,valid,tries,success;
constexpr int missing=-1000;  // strictly below every finite maximum used here

struct Join {
    int m,n; // positions 0 (a), 1..m, m+1 (w), m+2..n-1, n (b)
    int rem[13]={};
    vector<pair<int,int>> edges;
    const vector<int> &left,&right;
    Join(const Shape& L, const Shape& R,
         const vector<int>& A, const vector<int>& B)
        :m(L.size()),n(m+2+R.size()),left(A),right(B){
        copy(L.begin(),L.end(),rem+1);
        copy(R.begin(),R.end(),rem+m+2);
        choose(1,m+2);
    }

    // Build the sorted list of neighbors of each left group, allowing b.
    // The branch advancing to the next group ends the current list.
    void choose(int i,int start){
        if(i>m){
            finish(m+2);
            return;
        }
        choose(i+1,m+2);
        if(rem[i]>0) for(int j=start;j<=n;j++){
            if(j<n && rem[j]==0) continue;
            --rem[i]; if(j<n) --rem[j];
            edges.emplace_back(i,j);
            choose(i,j+1);
            edges.pop_back();
            ++rem[i]; if(j<n) ++rem[j];
        }
    }

    // Decide edges from a to right groups, then multiplicity at w and ab.
    void finish(int j){
        if(j==n){
            int s=0;
            for(int i=1;i<n;i++) if(i!=m+1) s+=rem[i];
            for(int h=0;h+s<=5;h++){
                rem[m+1]=h;
                evaluate();
                edges.emplace_back(0,n);
                evaluate();
                edges.pop_back();
            }
            return;
        }
        finish(j+1);
        if(rem[j]>0){
            --rem[j]; edges.emplace_back(0,j);
            finish(j+1);
            ++rem[j]; edges.pop_back();
        }
    }

    // local[e] counts crossings with new and unfinished edges.
    // inc[x] counts new edges spanning x, used only if rem[x] is positive.
    void evaluate(){
        ++ways;
        int local[11]={},inc[13]={};
        for(int e=0;e<(int)edges.size();e++){
            auto [i,j]=edges[e];
            for(auto [x,y]:edges)
                local[e]+=(i<x && x<j && j<y)||(x<i && i<y && y<j);
            for(int x=i+1;x<j;x++){
                local[e]+=rem[x]; ++inc[x];
            }
            if(local[e]>5) return;
        }
        Shape out;
        for(int i=1;i<n;i++) if(rem[i]){
            if(inc[i]>5) return;
            out.push_back(rem[i]);
        }
        ++valid;
        auto& target=dst[out];
        if(target.empty()) target.resize(pw[out.size()],missing);
        dest=target.data();
        gain=10*int(edges.size())-27;
        // cap[i] bounds the child's load. factor[i] is its output place
        // value, or zero when no copies survive into the parent.
        int idx=0,k=0;
        for(int i=1;i<n;i++){
            factor[i]=rem[i]? pw[k++]:0;
            idx+=factor[i]*inc[i];
            cap[i]=(i==m+1?0:rem[i]?5-inc[i]:5);
            deg[i]=0;
        }
        for(int e=0;e<(int)edges.size();e++){
            auto [i,j]=edges[e];
            int b=5-local[e];
            cap[i]=min(cap[i],b);
            cap[j]=min(cap[j],b);
            if(i && j<n) adj[i][deg[i]++]={j,b};
        }
        int a=0,b=0;
        for(int i=1;i<=m;i++) a+=cap[i]*pw[i-1];
        for(int i=m+2;i<n;i++) b+=cap[i]*pw[i-m-2];
        solve(1,a,b,idx);
    }

    int cap[13]={},factor[13],deg[13],*dest,gain;
    pair<int,int> adj[13][5];

    // a and b encode upper child loads, idx the minimum output vector
    // for the current branch. src is fixed throughout a pass. Updates to
    // dest will be propagated upward in all coordinates after that pass.
    void solve(int i,int a,int b,int idx){
        ++tries;
        if(left[a]==missing || right[b]==missing) return;
        int bound=left[a]+right[b]+gain;
        if(bound<=dest[idx]) return;
        while(i<n && (!cap[i] || (!factor[i] && !deg[i]))) ++i;
        if(i==n){
            dest[idx]=bound;
            ++success;
            return;
        }
        if(i>m){
            for(int d=0;d<=cap[i];d++)
                solve(i+1,a,b-(cap[i]-d)*pw[i-m-2],idx+d*factor[i]);
        }else{
            int old[5];
            for(int t=0;t<deg[i];t++) old[t]=cap[adj[i][t].first];
            for(int d=0;d<=cap[i];d++){
                int bb=b;
                for(int t=0;t<deg[i];t++){
                    auto [j,c]=adj[i][t];
                    cap[j]=min(old[t],c-d);
                    bb-=(old[t]-cap[j])*pw[j-m-2];
                }
                solve(i+1,a-(cap[i]-d)*pw[i-1],bb,idx+d*factor[i]);
            }
            for(int t=0;t<deg[i];t++) cap[adj[i][t].first]=old[t];
        }
    }
};

int main(){
    src[{}]={0};
    for(int iter=1;iter<=9;iter++){
        dst=src;
        ways=valid=tries=success=0;
        for(auto& [L,l]:src) for(auto& [R,r]:src)
            Join(L,R,l,r);
        int sz=0, sum=0;
        // Coordinatewise prefix maxima implement all relaxed parent loads.
        for(auto& [S,v]:dst){
            for(int p=1;p<(int)v.size();p*=6)
                for(int i=p;i<(int)v.size();i++) if(i/p%6)
                    v[i]=max(v[i],v[i-p]);
            for(int x:v) if(x!=missing){ ++sz; sum+=x; }
        }
        cerr << iter << " ways " << ways << " valid " << valid
             << " tried " << tries << " improved " << success
             << " size " << sz << " sum " << sum
             << " root " << dst[{}][0] << endl;
        src=dst;
        if(dst.at({})[0]>0) return 1;
        if(!success && sz==16807){
            for(const auto& [shape,values]:src){
                if(shape.empty()) cout<<'-';
                for(int m:shape) cout<<m;
                for(int x:values) cout<<' '<<x;
                cout<<'\n';
            }
            return 0;
        }
    }
    return 1;
}
\end{verbatim}
\endgroup

\end{document}